\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=27mm,right=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{needspace,setspace,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Arithmeticity of compact ball quotients with small cohomology},
 pdfauthor={Nuno Filipe Cardoso},pdfsubject={Numerical cycles, Hodge rigidity, period maps and arithmeticity},
 pdfkeywords={Complex ball quotient, arithmetic lattice, fake projective space, minifold, variation of Hodge structure, numerical cycles, exceptional collection}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {-3.25ex\@plus -1ex\@minus -.2ex}%
  {-\fontdimen2\font}%
  {\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[subsection]
\renewcommand{\thetheorem}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{theorem}}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\introprooftarget}{}
\newcommand{\linkintroto}[1]{\def\introprooftarget{proof:#1}}
\newtheoremstyle{introstatement}{\topsep}{\topsep}{\itshape}{}%
  {\bfseries}{.}{.5em}%
  {\thmname{#1}\thmnumber{ \hyperlink{\introprooftarget}{#2}}\thmnote{ \textnormal{(#3)}}}
\theoremstyle{introstatement}
\newtheorem{introtheorem}{Theorem}[section]

\newtheorem{introcorollary}[introtheorem]{Corollary}
\makeatletter
\newenvironment{mainproof}[2]
  {\begin{proof}[\normalfont\itshape\Hy@raisedlink{\hypertarget{proof:#2}{}}Proof of #1~\ref{#2}]}
  {\end{proof}}
\makeatother
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\B}{\mathbf B}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\PU}{\operatorname{PU}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Db}{D^b}
\newcommand{\Gam}{\widetilde\Gamma}
\newcommand{\N}{\mathrm N}
\numberwithin{equation}{subsection}
\renewcommand{\theequation}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{equation}}
\title{\shortstack[c]{Arithmeticity of compact ball quotients\\with small cohomology}}
\author{Nuno Filipe Cardoso}
\date{}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
\looseness=-1
We prove that every smooth compact complex ball quotient of dimension $n\geq2$ with the rational Betti numbers of $\PP^n$ is arithmetic, extending the surface results of B.~Klingler and \mbox{S.-K.~Yeung}. It follows that such quotients can exist only in complex dimensions two and four. We also establish a numerical arithmeticity criterion in even dimension. We complete the classification of compact K\"ahler manifolds with the integral cohomology ring of $\PP^n$ for $1\leq n\leq6$ by proving that every such manifold is biholomorphic to $\PP^n$, thereby answering a question of O.~Debarre in these dimensions. We further show that no smooth compact ball quotient of positive dimension admits a full exceptional collection. On an arbitrary smooth projective variety of even dimension $N$, we prove that any irreducible polarized complex variation of Hodge structure of rank $N+1$ whose Hodge bundles have numerical Chern classes proportional to powers of an ample class either has unitary monodromy or, up to duality, has two consecutive Hodge pieces of ranks $(1,N)$.
\end{abstract}
\pagestyle{plain}
\setcounter{tocdepth}{1}
\begingroup
\normalsize
\setstretch{1.035}
\setlength{\parskip}{0pt}
\hypersetup{linktoc=page}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.5em}}
\makeatother
\tableofcontents
\endgroup

\section{Introduction}

The complex ball is one of the possible universal covers of a compact K\"ahler manifold $X$ of dimension $n$, and Yau's theorem gives a precise numerical criterion for this to occur when $n\ge2$ and the canonical bundle is ample: it is enough to show equality in the Miyaoka--Yau inequality \cite{Yau}. Establishing such a uniformization remains a difficult problem, but once it is known, we can write $X=\B^n/\Gamma$, where $\Gamma<\PU(n,1)$ is a torsion-free cocompact lattice. Although $\Gamma$ need not be arithmetic, proving that it is allows us to apply number-theoretic volume formulas and results on integral homology that impose further restrictions on $X$. In this paper, we focus on this arithmeticity question, taking a compact ball quotient as our starting point and showing that its uniformizing lattice is arithmetic whenever $X$ has the rational Betti numbers of $\PP^n$.

\Needspace{8\baselineskip}
\subsection{Arithmeticity and numerical cycles}\label{sec:numericalsetup}
We first fix some notation. Write \mbox{$\B^n=\{z\in\C^n:\|z\|<1\}$} for the complex unit ball. We call a quotient $X=\B^n/\Gamma$, where $\Gamma<\PU(n,1)$ is a torsion-free cocompact lattice, a \emph{smooth compact ball quotient}. These quotients are projective and have ample canonical bundle.

We recall the definition of arithmeticity. A lattice $\Gamma<\PU(n,1)$ is \emph{arithmetic} if it is commensurable with
\[
 \phi\bigl(\mathbf G(\Z)\cap\mathbf G(\R)^\circ\bigr),
\]
where $\mathbf G$ is a connected semisimple algebraic group defined over $\Q$, and $\phi:\mathbf G(\R)^\circ\to\PU(n,1)$ is a continuous surjective homomorphism with compact kernel. Here $\mathbf G(\R)^\circ$ denotes the identity component, and integral points are taken in a fixed faithful rational representation. Two subgroups are commensurable if their intersection has finite index in both.

We call a ball quotient arithmetic when its uniformizing lattice is arithmetic. Finally, let $b_j(X)=\dim_{\Q}H^j(X,\Q)$ be the rational Betti numbers of $X$. Our main result is the following:

\linkintroto{thm:main}
\begin{introtheorem}[Arithmeticity criterion]\label{thm:main}\label{intro:main}
Let $X=\B^n/\Gamma$ be a smooth compact complex ball quotient of dimension $n\geq2$. If $b_j(X)=b_j(\PP^n)$ for every $j$, then $\Gamma$ is arithmetic. In even dimension, the same conclusion follows assuming only that the middle Betti number satisfies $b_n(X)=1$.
\end{introtheorem}

In the last assertion, Hard Lefschetz makes every even Betti number one, while proportionality and integrality force the odd cohomology to vanish. Integral torsion is allowed.

\Needspace{10\baselineskip}
G.~Prasad and \mbox{S.-K.~Yeung} proved that a compact \emph{arithmetic} ball quotient of dimension $n$ with the rational Betti numbers of $\PP^n$ can occur only in dimensions two and four \cite[Theorems~2 and~3]{PY}. Theorem~\ref{thm:main} removes the arithmeticity assumption and gives the following corollary:

\linkintroto{cor:dimensions}
\begin{introcorollary}\label{cor:dimensions}\label{intro:dimensions}
Let $X$ be a smooth compact ball quotient of complex dimension $n\geq2$. If $X$ has the rational Betti numbers of $\PP^n$, then $n=2$ or $4$.
\end{introcorollary}

In dimension two, we call a smooth compact complex surface with the same rational Betti numbers as $\PP^2$, but not biholomorphic to it, a \emph{fake projective plane}. Every such surface has ample canonical bundle and Chern numbers satisfying $c_1^2=3c_2=9$, so Yau's theorem shows that it is uniformized by the complex ball \cite{Yau}. Mumford constructed the first example using $p$-adic uniformization \cite{Mumford}, and the arithmeticity of these surfaces was subsequently proved by B.~Klingler \cite[Theorem~3]{Klingler} and \mbox{S.-K.~Yeung} \cite{Yeung,YeungErr}. Theorem~\ref{thm:main} recovers this arithmeticity result. With arithmeticity established, Prasad--Yeung used volume formulas to determine the arithmetic possibilities \cite{PYplanes,PYplanesAdd}, and Cartwright--Steger then completed the enumeration, obtaining one hundred fake projective planes up to biholomorphism, in fifty complex-conjugate pairs \cite{CS}.

In dimension four, the picture is less complete. Let $X$ be a compact K\"ahler fourfold with the same rational Betti numbers as $\PP^4$, but not biholomorphic to it. These hypotheses alone are not known to force ball uniformization, although Theorem~\ref{thm:main} shows that whenever the universal cover is the complex ball, the uniformizing lattice is arithmetic. Prasad--Yeung constructed four examples of such ball quotients in \cite[\S5]{PY}. Combining our arithmeticity theorem with their work and the geometric results of Wilson and Yeung \cite{Wilson,YeungFour}, we describe in \S\ref{sec:fourfolds} the resulting alternatives and the existence questions that remain open.

Corollary~\ref{cor:fake} gives a related dimension restriction without prescribing the universal cover: a smooth projective variety of general type of dimension $n\geq2$ with the rational Betti numbers and canonical Hilbert polynomial of $\PP^n$ can exist only for $n=2$ or $4$. The hypotheses force equality in the Miyaoka--Yau inequality and hence ball uniformization.

We recall that compact ball quotients need not be arithmetic: Mostow constructed nonarithmetic cocompact lattices in $\PU(2,1)$ \cite{Mostow}. Further examples in dimension two, both cocompact and noncocompact, were obtained by Deligne--Mostow \cite{DM} and Deraux--Parker--Paupert \cite{DPP1,DPP2}. Noncompact examples in dimension three arise from Deligne--Mostow theory and the Couwenberg--Heckman--Looijenga construction, with nonarithmeticity in the latter case proved by Deraux \cite{DM,CHL,Deraux}. No cocompact nonarithmetic examples are known in dimensions $n\geq3$, and no nonarithmetic lattices in $\PU(n,1)$ are known for $n\geq4$.

The cohomological hypothesis enters the proof through the intersection numbers of algebraic Chern classes. We can therefore formulate a more general result using numerical cycles. Let $\N^i(X)_{\Q}$ be the group of codimension-$i$ algebraic cycles with rational coefficients modulo numerical equivalence, where two cycles are equivalent if their intersections with every \mbox{complementary} cycle agree. We write $\equiv$ for this equivalence and set $\N^*(X)_{\Q}=\bigoplus_i\N^i(X)_{\Q}$ and $\rho(X)=\dim_{\Q}\N^1(X)_{\Q}$.

When $\rho(X)=1$, choose an ample line bundle $H$ whose class generates the integral numerical divisor group $\Pic(X)/{\equiv}$. Put $h=c_1(H)$, also viewed as a numerical class, and write
\[
 K_X\equiv rH,\qquad r\in\Z_{>0}.
\]
We call $r$ the \emph{primitive numerical canonical index}, with primitivity referring to the choice of $H$ in the numerical divisor lattice of $X$. Pullback to a finite cover need not preserve that primitivity.

\linkintroto{thm:numerical}
\begin{introtheorem}[Numerical arithmeticity]\label{thm:numerical}\label{intro:numerical}
Let $X=\B^n/\Gamma$ be a smooth compact ball quotient of even dimension $n\geq2$. Suppose that
\begin{equation}\label{eq:numericalhyp}
 \dim_{\Q}\N^i(X)_{\Q}=1\qquad(0\leq i\leq n).
\end{equation}
If $r\mid n+1$, then $\Gamma$ is arithmetic.
\end{introtheorem}

The ample powers $h^i$ are numerically nonzero, since $h^i\cdot h^{n-i}=h^n>0$. Thus~\eqref{eq:numericalhyp} is equivalent to $\N^i(X)_{\Q}=\Q h^i$ for $0\leq i\leq n$. This hypothesis leaves room for additional cohomology, including classes that are not algebraic.

For a ball quotient with the Betti numbers of $\PP^n$, proportionality excludes odd dimension and gives $K_X^n=(n+1)^n$ in even dimension. The identity $r^nH^n=(n+1)^n$ then forces $r\mid n+1$ by integrality, so Theorem~\ref{thm:numerical} yields Theorem~\ref{thm:main}.

Prasad--Yeung's obstruction already applies when the Euler characteristic agrees with that of $\PP^n$. Corollary~\ref{cor:numericalnonexistence} gives the corresponding numerical exclusion: there is no smooth compact ball quotient of even dimension $n\geq6$ satisfying
\[
 \chi(\OO_X)=1,\qquad
 \dim_{\Q}\N^i(X)_{\Q}=1\quad(0\leq i\leq n).
\]

\subsection{The Hodge-theoretic mechanism}
The proof of Theorem~\ref{thm:numerical} proceeds by studying the field conjugates of the uniformizing representation. We follow the geometric strategy used by Klingler for fake projective planes~\cite{Klingler}: in the nonunitary case, Hodge theory produces a holomorphic map between balls, and the divisor lattice forces equality in the Schwarz--Pick inequality. The higher-dimensional argument combines positivity of the Chern and Segre numbers at the extremal Hodge pieces with equivariant transfer, which places their Chern classes in the pullback of the numerical cycle ring of $X$. These ingredients control the Hodge decomposition, while descent of the period line supplies the discrete constraint needed for equality.

Choose a finite Galois \'etale cover \mbox{$\pi\colon Y\to X$} whose uniformizing representation lifts to $\SU(n,1)$. The defining local system on $Y$ is cohomologically rigid by Calabi--Vesentini and Weil~\cite{CV,Weil}. Local rigidity gives a number field of definition, and Esnault--Groechenig's theorem supplies integral monodromy~\cite{EG}. Simpson's theorem then realizes each field conjugate as a polarized complex variation of Hodge structure~\cite{Simpson}. Write $E=\bigoplus E^q$ for the corresponding holomorphic Higgs bundle, indexed so that the Higgs field lowers $q$ by one. The highest and lowest pieces have the largest and smallest indices for which $E^q\ne0$. We must determine their ranks.

The numerical hypothesis is on $X$, and the numerical cycle groups of $Y$ may be larger. The full inverse image of $\Gamma$ in $\SU(n,1)$ nevertheless acts on the Hodge pieces. Their Chern classes are invariant under deck transformations, so transfer places them in the pullback of the numerical cycle ring of $X$. They are therefore rational multiples of powers of $\pi^*h$. This verifies the hypothesis needed for our Hodge reduction theorem, which we prove on an arbitrary smooth projective variety of even dimension.

\Needspace{7\baselineskip}
\linkintroto{thm:hodge}
\begin{introtheorem}[Hodge reduction]\label{thm:hodge}\label{intro:hodge}
Let $Z$ be a smooth projective variety of even dimension $N\geq2$, with an ample rational divisor class $u$. Let $E=\bigoplus E^q$ arise from an irreducible polarized complex variation of Hodge structure of rank $N+1$. Suppose that every $c_i(E^q)$ is a rational multiple of $u^i$ in $\N^i(Z)_{\Q}$. Then the local system is unitary or, after duality, its nonzero Hodge pieces have consecutive indices and ranks $(1,N)$ from highest to lowest.
\end{introtheorem}

To prove the theorem, use the coefficients of $c_i(E^q)$ in the ample powers $u^i$ to form scalar Chern polynomials $P_q(t)$. Their product has degree at most $N+1$, the total rank. Flatness forces its coefficients in degrees $1,\ldots,N$ to vanish, so
\[
 \prod_q P_q(t)=1+\beta t^{N+1}.
\]
In the surface case of this argument, a rank-three variation has, up to duality, Hodge ranks $(3)$, $(1,2)$ or $(1,1,1)$. The first case is unitary. In the nonunitary case, the positive degree of the highest piece forces $\beta\ne0$, and ranks $(1,1,1)$ would factor $1+\beta t^3$ into three real linear polynomials, which is impossible since this cubic has only one real root.

In higher dimension, the range of possible Hodge decompositions grows. The Chern and Segre inequalities for the highest piece allow us to treat them together through the positive-factorization theorem of Section~\ref{sec:polynomials}. Applying the same argument to the dual variation forces the highest and lowest ranks to be $1$ and $N$ in some order. Together they exhaust the total rank. The parity hypothesis is essential: Example~\ref{ex:oddhodge} constructs a threefold with a nonunitary variation of ranks $(2,2)$ satisfying the same Chern-class conditions.

Applied on $Y$, the theorem gives Hodge ranks $(1,n)$ for each nonunitary conjugate, after dualizing when necessary. The resulting period map is a holomorphic map $\B^n\to\B^n$. It remains to prove that it is an automorphism. Let $L$ be its period line on $Y$, and let $A$ be the source tautological line, so that $A^{n+1}\simeq K_Y$. The finite center of $\SU(n,1)$ acts on these lines by scalars. Twisting $L$ by a suitable power of $A$ cancels this action and allows descent to $X$. Writing $c_1(L)=\lambda\pi^*h$, descent and the hypothesis $r\mid n+1$ give the first constraint below, while positivity and Schwarz--Pick give the second:
\[
 \lambda\in\frac{r}{n+1}\Z,
 \qquad 0<\lambda\leq\frac{r}{n+1}.
\]
Thus $\lambda=r/(n+1)$, the coefficient of $c_1(A)$. Equality of the classes forces equality of the metrics, and the period map is a ball automorphism. Each nonunitary conjugate is consequently identified with the defining representation up to projective conjugacy and duality.

The final step uses the adjoint trace field. The polarizations of the conjugate variations make the adjoint trace field totally real. Projective conjugacy and duality preserve adjoint traces, so any embedding of the coefficient field that produces a nonunitary conjugate fixes the adjoint trace field. At every real place other than the original one, the monodromy is therefore unitary and the corresponding real factor is compact. Together with integrality, this gives arithmeticity. For the general trace-field and Hodge-theoretic framework for complex hyperbolic lattices, see Bader--Fisher--Miller--Stover~\cite[Theorem~1.5]{BFMS} and Baldi--Ullmo~\cite[Theorem~1.3.1]{BU}.

\subsection{Characterizations of projective space}
The integral cohomology ring retains torsion and cup-product information that the rational Betti numbers do not see. Fujita's cohomological characterization conjecture $(C_n)$ asks whether an $n$-dimensional Fano manifold with the integral cohomology ring of $\PP^n$ must be isomorphic to $\PP^n$. He proved this for $n\leq5$ \cite{Fujita}. A.~S.~Libgober and J.~W.~Wood proved that a compact K\"ahler manifold with the homotopy type of $\PP^n$ is biholomorphic to $\PP^n$ for $n\leq6$ \cite{LW}, which also implies $(C_6)$. O.~Debarre asked the same question for all compact K\"ahler manifolds, without requiring the anticanonical bundle to be ample. Using the cohomological content of Fujita's and Libgober--Wood's arguments, he reduced the question in dimensions at most six to compact ball quotients of dimensions four and six \cite{Debarre}.

Theorem~\ref{thm:main} makes both alternatives arithmetic. Prasad--Yeung's volume theorem excludes the sixfold case, while their first-homology theorem shows that the fourfolds have nonzero first integral homology \cite[Theorem~4]{PY}. The prescribed integral cohomology ring forces this homology group to vanish. We therefore obtain the following characterization.

\Needspace{7\baselineskip}
\linkintroto{cor:Debarre}
\begin{introcorollary}\label{cor:Debarre}\label{intro:Debarre}
Let $X$ be a compact K\"ahler manifold of complex dimension~$1\leq n\leq6$.~If
\[
 H^*(X,\Z)\simeq H^*(\PP^n,\Z)\qquad\text{as graded rings},
\]
then $X$ is biholomorphic to $\PP^n$.
\end{introcorollary}

Arithmeticity also gives restrictions on full exceptional collections. A.~Beilinson exhibited a full exceptional collection of $n+1$ line bundles in $\Db(\PP^n)$ \cite{Beilinson}. A smooth projective $n$-fold admitting a full exceptional collection of $n+1$ objects is called a \emph{minifold}. Fullness means generation of the entire derived category. The objects may be arbitrary complexes, with no strongness assumption. The existence of a full exceptional collection of length $n+1$ forces both the Betti numbers of $\PP^n$ and the vanishing of first integral homology.

Galkin--\allowbreak Katzarkov--\allowbreak Mellit--\allowbreak Shinder proved that the only \emph{Fano} four-dimensional minifold is $\PP^4$, and reduced every other four-dimensional possibility to a nonarithmetic fake projective fourspace \cite{GKMS}. The arithmeticity theorem excludes that remaining possibility and gives a characterization without the Fano hypothesis.

\linkintroto{cor:minifold}
\begin{introcorollary}\label{cor:minifold}\label{intro:minifold}
A smooth complex projective fourfold admits a full exceptional collection of five objects if and only if it is isomorphic to $\PP^4$.
\end{introcorollary}

On a compact ball quotient, proportionality forces every full exceptional collection to have length $n+1$. Combining the fourfold result with the known surface case excludes full exceptional collections on compact ball quotients in every positive dimension.

\linkintroto{cor:ballcollections}
\begin{introcorollary}\label{cor:ballcollections}\label{intro:ballcollections}
No smooth compact ball quotient of positive dimension admits a full exceptional collection.
\end{introcorollary}

The four-dimensional obstructions in Corollaries~\ref{cor:Debarre}, \ref{cor:minifold} and~\ref{cor:ballcollections} all use Prasad--Yeung's first-homology theorem \cite[Theorem~4]{PY}, directly or through the minifold reduction of Galkin et al.

Section~\ref{sec:polynomials} proves the polynomial factorization used in the Hodge reduction theorem of Section~\ref{sec:hodge}. Section~\ref{sec:descent} develops the descent argument for period lines, and Section~\ref{sec:conjugates} applies it to conjugate representations to prove arithmeticity. Section~\ref{sec:applications} gives the dimension restrictions and the geometric characterizations.

\subsection{Conventions}
We work over $\C$ and assume that all varieties and manifolds are connected. Dimensions are understood to be complex, and compact K\"ahler manifolds are allowed where explicitly stated. Betti numbers are taken with rational coefficients, and we write $h^{p,q}(X)=\dim_{\C}H^q(X,\Omega_X^p)$ for the Hodge numbers. Products of numerical classes denote intersection products, while Chern classes written without a specified bundle refer to $T_X$. We use $\Db(X)$ for the bounded derived category of coherent sheaves on $X$, and denote the holomorphic and topological Euler characteristics of $X$ by $\chi(\OO_X)$ and $e(X)$, respectively.

\Needspace{10\baselineskip}
\section{Positive factorizations in odd degree}\label{sec:polynomials}

Proposition~\ref{prop:factorization} shows that the coefficient conditions arising in the Hodge argument force one of the factors in $P(t)Q(t)=1+\beta t^m$ to be linear when $m$ is odd. In Section~\ref{sec:hodge}, this will imply that one of the extremal Hodge bundles has rank one. The proof starts with a rationality lemma that permits a rescaling of the variable. Gauss's lemma then gives integer coefficients, and their signs determine the factors.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:radius}
Let $m\geq1$ be odd, let $\beta\in\Q^*$, and let $P\in\Q[t]$ be a nonconstant divisor of $1+\beta t^m$. Suppose that $P(0)=1$ and $P'(0)\ne0$. Then $c=|\beta|^{1/m}$ is rational.
\end{lemma}
\begin{proof}
Write
\[
 P(t)=\prod_{\nu=1}^{a}(1+\alpha_\nu t)
     =\sum_{i=0}^{a}p_i t^i.
\]
All $\alpha_\nu$ have modulus $c$. Comparing the two highest-degree coefficients gives
\[
 \frac{p_{a-1}}{p_a}
   =\sum_\nu\alpha_\nu^{-1}
   =\sum_\nu\frac{\overline{\alpha_\nu}}{c^2}
   =\frac{\overline{\sum_\nu\alpha_\nu}}{c^2}
   =\frac{p_1}{c^2},
\]
where the last equality uses $\sum_\nu\alpha_\nu=p_1\in\Q$. The equality includes $a=1$, with $p_{a-1}=p_0=1$. Since $p_1\ne0$, it implies $p_{a-1}\ne0$ and
\[
 c^2=\frac{p_ap_1}{p_{a-1}}\in\Q_{>0}.
\]
Now $c^m=|\beta|\in\Q$, and $m$ is odd, so
\[
 c=\frac{c^m}{(c^2)^{(m-1)/2}}\in\Q_{>0}.\qedhere
\]
\end{proof}

Once the common modulus is rational, we can rescale to place all roots on the unit circle, where integrality and the signs of the coefficients determine the normalized factors.

\Needspace{13\baselineskip}
\begin{proposition}[Positive factorization]\label{prop:factorization}
Let $m\geq3$ be odd. Suppose that nonconstant polynomials $P,Q\in\Q[t]$ satisfy
\[
 P(0)=Q(0)=1,\qquad P(t)Q(t)=1+\beta t^m,
 \qquad\beta\ne0.
\]
Assume that $P(t)$ and $Q(-t)$ have nonnegative coefficients and that $P'(0)>0$. Then $c=|\beta|^{1/m}\in\Q_{>0}$, and the factorization is one of the following:
\begin{align*}
 \beta=c^m:\quad &P(t)=1+ct,
 &Q(t)&=\sum_{i=0}^{m-1}(-ct)^i,\\
 \beta=-c^m:\quad &P(t)=\sum_{i=0}^{m-1}(ct)^i,
 &Q(t)&=1-ct.
\end{align*}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:radius}, $c$ is rational. Set
\[
 A(t)=P(t/c),\qquad B(t)=Q(-t/c),\qquad
 \varepsilon=\operatorname{sgn}\beta.
\]
Then
\begin{equation}\label{eq:normalized}
 A(t)B(-t)=1+\varepsilon t^m.
\end{equation}
Since the roots of $A$ have modulus one and its constant coefficient is one, its leading coefficient has absolute value one. Positivity then makes it one. Thus $A$ is a monic rational divisor of $t^m+\varepsilon$, so Gauss's lemma gives $A\in\Z[t]$. Polynomial division in \eqref{eq:normalized} also gives $B\in\Z[t]$.

Both polynomials have nonnegative integer coefficients and constant coefficient one. Comparison of the linear terms in \eqref{eq:normalized} gives
\[
 B'(0)=A'(0)=\frac{P'(0)}{c}>0.
\]
Their linear coefficients are therefore positive integers.

If $\varepsilon=1$, evaluation at $t=1$ yields
\[
 A(1)B(-1)=2.
\]
Here $A(1)\geq2$ and $B(-1)$ is an integer, so $A(1)=2$. The constant and linear coefficients already contribute at least two to this sum of nonnegative integers. Hence $A=1+t$, and division proves the first assertion.

If $\varepsilon=-1$, evaluation at $t=-1$ yields, by oddness of $m$,
\[
 A(-1)B(1)=2.
\]
The same argument applied to $B$ gives $B=1+t$. Division proves the second assertion.
\end{proof}

\begin{remark}\label{rem:oddness}
Oddness is essential to this polynomial statement. In even degree the identity
\[
 \left(1+t+\frac{t^2}{2}\right)
 \left(1-t+\frac{t^2}{2}\right)=1+\frac{t^4}{4}
\]
satisfies both coefficient inequalities but has two quadratic factors. For the cohomological arithmeticity theorem, proportionality already excludes odd complex dimension. The numerical theorem assumes even dimension. Thus the rank $m=n+1$ is odd in both applications.
\end{remark}

\section{Extremal Hodge bundles}\label{sec:hodge}

We apply the polynomial argument to the Hodge decomposition of an irreducible variation. Flatness constrains the product of the Chern polynomials, while curvature at the extremal pieces supplies the Chern and Segre inequalities. Only the Chern classes of the Hodge pieces need to be proportional to powers of one ample class. No restriction on the other numerical classes is required.

Let $Z$ be a smooth projective variety of dimension $N\geq1$, and let $u$ be an ample rational divisor class. For a vector bundle $F$, put
\[
 \deg_u(F)=\int_Zc_1(F)u^{N-1}.
\]
We use the quotient convention for $\PP(F)$: it parametrizes one-dimensional quotients of $F$. The bundle $F$ is \emph{nef} if its quotient tautological line $\OO_{\PP(F)}(1)$ has nonnegative degree on every curve. Our Segre convention is
\begin{equation}\label{eq:segre}
 \sum_{i\geq0}S_i(F)t^i
   =\left(\sum_{i\geq0}(-1)^ic_i(F)t^i\right)^{-1}.
\end{equation}
For $q:\PP(F)\to Z$, $a=\rk F$ and $\xi=c_1(\OO_{\PP(F)}(1))$, the projective-bundle formula gives $S_i(F)=q_*\xi^{a-1+i}$.

\subsection{Curvature at the ends}
A polarized complex variation of Hodge structure is a flat complex bundle with a smooth Hodge decomposition and a flat Hermitian polarization satisfying Griffiths transversality and the Hodge positivity conditions. We suppress the weight and the second Hodge index, and write its associated holomorphic Higgs bundle as
\[
 E=\bigoplus_q E^q,\qquad
 \theta:E^q\longrightarrow E^{q-1}\otimes\Omega_Z^1,
 \qquad\theta\wedge\theta=0.
\]
Thus the Higgs field lowers the index by one. Write $h_E$ for the Hodge metric, $D_{h_E}$ for its Chern connection, and $\theta_{h_E}^\dagger$ for the metric adjoint of the Higgs field. The flat connection is given by
\begin{equation}\label{eq:harmonic}
 \nabla=D_{h_E}+\theta+\theta_{h_E}^\dagger,
\end{equation}
and $D_{h_E}$ preserves the Hodge pieces. We call the nonzero pieces with largest and smallest index the \emph{highest} and \emph{lowest} pieces.

A local system is \emph{irreducible} if its monodromy has no nonzero proper invariant subspace, and \emph{unitary} if its monodromy preserves a positive definite Hermitian form. For an irreducible local system, $(E,\theta)$ is stable of degree zero with respect to $u$ \cite[Theorem 1 and Corollary 1.3]{Simpson}. Thus every nonzero proper holomorphic subbundle preserved by $\theta$, which we call a Higgs subbundle, has negative degree.

For a Hermitian bundle $(F,h)$ with Chern connection $D_F$, we use the curvature convention $\Theta_F=D_F^2$, with first Chern form $c_1(F,h)=\frac{i}{2\pi}\Tr\Theta_F$. If $\Theta_F=\sum_{j,k}R_{j\bar k}\,dz_j\wedge d\bar z_k$, Griffiths semipositivity means
\[
 \sum_{j,k}\langle R_{j\bar k}e,e\rangle v_j\bar v_k\geq0
\]
for every tangent vector $v$ and fiber vector $e$.

In the curvature equation for an interior Hodge piece, the two adjacent Higgs arrows contribute with opposite signs. At the highest piece there is no incoming arrow, so the remaining term makes the bundle semipositive. This controls its Segre numbers as well as its degree, and it is this additional positivity that the factorization argument needs.

\begin{lemma}\label{lem:extremal}
Suppose that the local system is irreducible and that at least two Hodge pieces are nonzero. The highest piece and the dual of the lowest piece are nef and have strictly positive degree.
\end{lemma}
\begin{proof}
Let $F$ be the highest piece, and let $\Theta_F$ be the curvature of its Chern connection. The adjoint Higgs field raises Hodge index and vanishes on $F$. The highest diagonal block of the flatness equation for \eqref{eq:harmonic} is therefore
\[
 \Theta_F=-\theta_{h_E}^\dagger\wedge\theta.
\]
Its Hermitian coefficient in a tangent direction $v$ is $\theta(v)^*\theta(v)$. In particular its pairing with a fiber vector $e$ is $\|\theta(v)e\|^2\geq0$, the usual semipositivity of the highest Hodge bundle. See \cite[\S III.A and (IV.B.11)]{GG}. The quotient metric on $\OO_{\PP(F)}(1)$ is semipositive, so $F$ is nef.

The sum $E_{<\max}$ of the pieces below $F$ is a nonzero proper Higgs subbundle, because $\theta$ lowers the index. Stability gives
\[
 \deg_u(E_{<\max})<0,\qquad
 \deg_u(F)=-\deg_u(E_{<\max})>0.
\]
Thus the semipositivity is not numerically trivial. The highest piece of the dual variation is the dual of the original lowest piece. The same argument applies to it.
\end{proof}

For a nef vector bundle $F$, the Chern and Segre numbers satisfy
\begin{equation}\label{eq:numericalpositivity}
 \int_Zc_i(F)u^{N-i}\geq0\quad(1\leq i\leq\min\{\rk F,N\}),
 \qquad
 \int_ZS_i(F)u^{N-i}\geq0\quad(1\leq i\leq N).
\end{equation}
These inequalities are a special case of Demailly--Peternell--Schneider \cite[Theorem 2.5]{DPS}. For the Segre classes the inequalities follow directly from the projective-bundle formula, since the relevant intersections are products of nef classes. We use numerical inequalities, so no pointwise positivity assertion for higher Chern forms is required.

\subsection{Flatness and the complementary polynomial}
If $c_i(F)\equiv p_i u^i$ and $S_i(F)\equiv s_i u^i$, then \eqref{eq:numericalpositivity} gives $p_i,s_i\geq0$, since $\int_Zu^N>0$. Flatness identifies the Segre series of the highest piece, through degree $N$, with the signed Chern polynomial of the complementary direct sum. The positivity of the highest bundle alone therefore supplies the sign conditions required in Proposition~\ref{prop:factorization}.

\Needspace{4\baselineskip}
\begin{mainproof}{Theorem}{thm:hodge}
Put $m=N+1$. If there is only one piece, then $\theta=0$ and \eqref{eq:harmonic} is a unitary connection. Suppose there are at least two pieces, of ranks $a_j$. Write
\[
 c_i(E^j)\equiv p_{j,i}u^i,\qquad
 P_j(t)=1+\sum_{i=1}^{a_j}p_{j,i}t^i\in\Q[t].
\]
Every $a_j\leq N$ because at least two pieces are nonzero, so all these coefficients lie within the dimension of $Z$. The Higgs bundle $E$ has the same underlying smooth bundle as the flat local system, so its total rational Chern class is one and its positive-degree Chern classes are numerically zero. Since $u^i\ne0$ in $\N^i(Z)_{\Q}$ for $i\leq N$ and $\sum a_j=m$, multiplicativity gives the polynomial identity
\begin{equation}\label{eq:fullproduct}
 \prod_jP_j(t)=1+\beta t^m\qquad(\beta\in\Q).
\end{equation}
This is an identity in $\Q[t]$: flatness imposes no condition on the coefficient of degree $N+1$, which lies above the dimension of $Z$.

If $\beta=0$, every factor in \eqref{eq:fullproduct} is one. All first Chern classes then vanish, contrary to the positive degree of the highest piece in Lemma~\ref{lem:extremal}. Thus $\beta\ne0$. The product has degree $m$, equal to the sum of the rank bounds. Every $P_j$ therefore has degree exactly $a_j$.

Let $F$ be the highest piece, let $P=P_F$, and let $Q$ be the product of the other polynomials. Lemma~\ref{lem:extremal} and \eqref{eq:numericalpositivity} make every coefficient of $P$ nonnegative and its linear coefficient positive: divide the corresponding intersection numbers by $\int_Zu^N>0$. Writing $S_i(F)\equiv s_i u^i$, the same inequalities give $s_i\geq0$ for $1\leq i\leq N$. By \eqref{eq:segre} and oddness of $m$,
\[
 \frac1{P(-t)}=\frac{Q(-t)}{1-\beta t^m}
          \equiv Q(-t)\pmod{t^m}.
\]
Since $\deg Q=m-\rk F\leq N$, every coefficient of $Q(-t)$ occurs among these Segre coefficients. Thus $P$ and $Q$ satisfy Proposition~\ref{prop:factorization}.

It follows that the highest piece has rank $1$ if $\beta>0$, and rank $m-1$ if $\beta<0$. To determine the other end, apply the same reasoning to the dual variation: dualizing replaces each Chern polynomial $P_j(t)$ by $P_j(-t)$, so the full product becomes $1-\beta t^m$. Since the highest piece of the dual is the dual of the original lowest piece, the lowest rank is $m-1$ if $\beta>0$, and $1$ if $\beta<0$. These two ranks sum to $m$, leaving no intermediate pieces.

The indices must be consecutive and the connecting Higgs arrow nonzero, since otherwise the highest piece would itself be Higgs invariant, contradicting its positive degree and stability. After dualizing if necessary, the highest piece is a line.
\end{mainproof}

The rank $N+1$ leaves exactly one coefficient beyond the dimension. In larger rank the product need not be a binomial, whereas in rank at most $N$ no coefficient remains free. This gives the following unitarity statement.

\Needspace{5\baselineskip}
\begin{corollary}[Low-rank unitarity]\label{cor:lowrank}
Let $Z$ be a smooth projective $N$-fold with $N\geq1$, let $u$ be an ample rational divisor class, and let an irreducible polarized complex variation of Hodge structure have rank at most $N$. If every Hodge-piece Chern class $c_i(E^q)$ is numerically a rational multiple of $u^i$, then its monodromy is unitary.
\end{corollary}
\begin{proof}
The product of the Hodge-piece Chern polynomials has degree at most $N$, so flatness makes it exactly $1$ in $\Q[t]$. Every factor is therefore $1$, and the highest piece has degree zero. By Lemma~\ref{lem:extremal}, only one Hodge piece can be nonzero. The Higgs field then vanishes and the polarized flat connection is unitary.
\end{proof}

\subsection{An odd-dimensional example}\label{sec:oddhodge}
The even-dimensional hypothesis in the Hodge reduction theorem cannot be dropped. The quadratic factorization in Remark~\ref{rem:oddness} is realized by the Hodge bundles of the following example.

\begin{example}\label{ex:oddhodge}
There is a smooth projective threefold $Z$ carrying an irreducible nonunitary polarized complex variation of Hodge structure of rank four and Hodge ranks $(2,2)$, whose Hodge-piece Chern classes are rational multiples of powers of a single ample class.
\end{example}
\begin{proof}[Construction]
Let $D=\SU(2,2)/S(U(2)\times U(2))$ be the domain of negative two-planes in $\C^4$, and choose a torsion-free cocompact lattice $\Lambda\subset\SU(2,2)$. Such lattices can be obtained from the Hermitian form $\operatorname{diag}(1,1,-\sqrt2,-\sqrt2)$ over $\Q(\sqrt2,i)$: it has signature $(2,2)$ at one real place of $\Q(\sqrt2)$ and is definite at the other. Definiteness makes the group anisotropic over $\Q(\sqrt2)$, so the arithmetic lattice is cocompact \cite{BHC}. Passage to a torsion-free subgroup then gives $\Lambda$.

The quotient $M=D/\Lambda$ is a smooth projective fourfold with ample canonical bundle. The standard representation gives a polarized complex variation with two Hodge bundles $F$ and $G$ of rank two. Here $F$ is the tautological negative-plane subbundle of the flat holomorphic bundle $V$, and $G=V/F$. The identities
\[
 T_M\simeq F^*\otimes G,\qquad \det V\simeq\OO_M
\]
give $K_M\simeq(\det F)^4$. Thus $L=\det F$ is ample. Put
\[
 x=c_1(F),\qquad a=c_2(F),\qquad b=c_2(G).
\]
Flatness gives $c(F)c(G)=1$ in rational cohomology. Comparing degrees one, two and three, we obtain
\[
 c_1(G)=-x,\qquad a+b=x^2,\qquad x(b-a)=0,
\]
and hence $x(a-x^2/2)=x(b-x^2/2)=0$.

Take a smooth divisor $i:Z\hookrightarrow M$ in $|L^{\otimes k}|$ for sufficiently large $k$, and let $u=i^*x$. Weak Lefschetz identifies $H^2(M,\Q)$ with $H^2(Z,\Q)$. For every $d\in H^2(M,\Q)$,
\[
 \int_Z i^*\!\left(a-\frac{x^2}{2}\right)i^*d
 =k\int_M\left(a-\frac{x^2}{2}\right)xd=0.
\]
Poincar\'e duality on $Z$ therefore gives $i^*a=u^2/2$, and the same argument applies to $b$. Consequently
\[
 c_1(F|_Z)=u,\qquad c_1(G|_Z)=-u,\qquad
 c_2(F|_Z)=c_2(G|_Z)=\frac{u^2}{2}.
\]
Higher Chern classes vanish because the bundles have rank two. These cohomological identities imply the required numerical proportionality, with $u$ ample.

The Lefschetz theorem also identifies $\pi_1(Z)$ with $\pi_1(M)=\Lambda$. Borel density makes the standard monodromy irreducible, and any invariant Hermitian form is a real scalar multiple of its form of signature $(2,2)$, so it is not unitary. The restricted variation has rank $4=\dim Z+1$ and Hodge ranks $(2,2)$, unchanged by duality. It therefore satisfies all the hypotheses of Theorem~\ref{thm:hodge} except even dimension, while failing its conclusion.
\end{proof}

\section{The canonical root and equivariant descent}\label{sec:descent}

Let $X=\B^n/\Gamma$ be a smooth compact ball quotient of dimension $n\geq2$, and put $m=n+1$. We first construct an $m$-th root of the canonical bundle on a finite \'etale cover of $X$. Equivariant descent then relates suitably twisted period lines on the cover to line bundles on $X$. Their numerical divisor classes provide the discrete constraint used to force equality in the Schwarz--Pick inequality.

The ball parametrizes negative lines for a Hermitian form of signature $(n,1)$, and its tautological bundle carries a natural action of $\SU(n,1)$. Since $\Gamma$ need not lift to this group, we use its full inverse image and keep track of the central action on each bundle.

\subsection{A finite cover with a linear lift}
Let $\mu_m\subset\C^*$ be the group of $m$-th roots of unity, identified with the scalar center of $\SU(n,1)$. The full inverse image $\Gam$ of $\Gamma$ gives a central extension
\begin{equation}\label{eq:centralextension}
 1\longrightarrow\mu_m\longrightarrow\Gam
   \longrightarrow\Gamma\longrightarrow1.
\end{equation}
The group $\Gam$ is finitely generated, since $\Gamma$ is. Selberg's lemma, followed by passage to a normal core, gives a torsion-free finite-index normal subgroup $\Lambda\triangleleft\Gam$. It meets $\mu_m$ trivially, so its projective image $\bar\Lambda$ is isomorphic to $\Lambda$, and
\[
 Y=\B^n/\bar\Lambda\xrightarrow{\ \pi\ }X
\]
is a finite \'etale Galois cover. Write
\[
 G=\Gam/\Lambda,
 \qquad G_0=\Gamma/\bar\Lambda.
\]
Then
\[
 1\longrightarrow\mu_m\longrightarrow G\longrightarrow G_0
 \longrightarrow1
\]
is exact. The group $G_0$ acts freely on $Y$, while $G$ acts through $G_0$ with kernel $\mu_m$. A \emph{$G$-linearization} of a holomorphic bundle is an action by holomorphic bundle maps that are linear on the fibers and cover this action on $Y$. Although the center fixes every point of the base, it may act nontrivially on the fibers. Descent to $X$ will become possible once this central action is trivial, so that the linearization factors through $G_0$.

Let $\rho_0:\Gam\hookrightarrow\SL_m(\C)$ be the defining representation. Its restriction to $\Lambda$ defines the flat holomorphic bundle $V_0=(\B^n\times\C^m)/\Lambda$ on $Y$. For $\gamma\in\Gam$, the action
\[
 (z,v)\longmapsto(\gamma z,\rho_0(\gamma)v)
\]
induces a $G$-linearization. In the negative-line model of $\B^n$, the tautological line gives a holomorphic subbundle $A\subset V_0$. It is $G$-linearized, and $\zeta I\in\mu_m$ acts on it by $\zeta$.

At a negative line $\ell$, the tangent space is $\Hom(\ell,\C^m/\ell)$. Tensoring the tautological sequence by $A^{-1}$ therefore gives the $G$-equivariant Euler sequence
\begin{equation}\label{eq:euler}
 0\longrightarrow\OO_Y\longrightarrow A^{-1}\otimes V_0
  \longrightarrow T_Y\longrightarrow0.
\end{equation}
The determinant of $V_0$ is equivariantly trivial. Taking determinants in \eqref{eq:euler}, and then Chern classes, gives
\begin{equation}\label{eq:canonicalroot}
 A^m\simeq K_Y,\qquad
 c_i(T_Y)=(-1)^i\binom mi c_1(A)^i.
\end{equation}
The isomorphism $A^m\simeq K_Y$ respects the $G$-linearizations. The Chern identities hold in rational cohomology: tensoring a flat connection on $V_0$ with a connection on $A^{-1}$ gives scalar curvature repeated $m$ times, and hence total Chern class $(1-c_1(A))^m$ through degree $n$. Both conclusions come from the same equivariant Euler sequence and require no splitting of \eqref{eq:centralextension}.

\subsection{Curvature of the canonical root}
Fix the Hermitian form $\sum_{i=1}^n|v_i|^2-|v_m|^2$ on $\C^m$. The positive metric on the negative tautological line assigns squared norm $1-\|z\|^2$ to its frame $(z,1)$. Thus its first Chern form is
\begin{equation}\label{eq:ballform}
 \kappa=-\frac{i}{2\pi}\partial\bar\partial
                 \log(1-\|z\|^2)>0.
\end{equation}
The form is invariant under ball automorphisms. Write $\kappa_X$ and $\kappa_Y=\pi^*\kappa_X$ for its descents to $X$ and $Y$. The determinant of its metric matrix is a positive constant times $(1-\|z\|^2)^{-m}$, so the canonical metric has first Chern form $m\kappa$. Kodaira's embedding theorem therefore makes $X$ projective and $K_X$ ample.

We use the normalization~\eqref{eq:ballform} for both the source canonical root and the target period line.

\subsection{Proportionality identities}
Put $\alpha=c_1(K_X)/m\in H^2(X,\Q)$, so that $\pi^*\alpha=c_1(A)$. Since pullback along $\pi$ is injective in rational cohomology, the Chern identities~\eqref{eq:canonicalroot} give
\[
 c_i(T_X)=(-1)^i\binom mi\alpha^i.
\]
Hirzebruch proportionality \cite{Hirzebruch} gives $\chi(\OO_X)=(-1)^n\int_X\alpha^n$. Taking the top Chern number and using ampleness of $K_X$, we obtain
\begin{equation}\label{eq:proportionality}
 K_X^n=m^n(-1)^n\chi(\OO_X),\qquad
 e(X)=m\chi(\OO_X),\qquad
 (-1)^n\chi(\OO_X)>0.
\end{equation}
In particular, if $X$ has the rational Betti numbers of $\PP^n$, then $n$ is even and $K_X^n=m^n$.

\subsection{Characters and equality}
In this subsection, we also assume $\rho(X)=1$. Choose $H$, $h$ and $r$ as in Section~\ref{sec:numericalsetup}, so that $K_X\equiv rH$, and put $u=\pi^*h$. We impose $r\mid m$ only in Proposition~\ref{prop:equality}.

For line bundles on a smooth projective variety, numerical triviality is equivalent to vanishing of the real first Chern class. Thus $K_X\equiv rH$ gives
\[
 c_1(A)=\frac rm u\quad\text{in }H^2(Y,\R).
\]
Every line bundle $M$ on $X$ similarly has $c_1(\pi^*M)=bu$ in real cohomology, for an integer $b$. The class $u$ need not be primitive on $Y$. The integer comes from the numerical divisor lattice on $X$.

Twisting a linearized line bundle by a power of $A$ cancels its central character and allows descent to $X$. The numerical divisor lattice there then gives a congruence for its first Chern class.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:character}
Let $L$ be a $G$-linearized holomorphic line bundle on $Y$. If $\mu_m$ acts on $L$ by the character $\zeta\mapsto\zeta^j$, then
\[
 L\otimes A^{-j}\simeq\pi^*M
\]
for a line bundle $M$ on $X$. Consequently $c_1(L)=\lambda u$ in real cohomology, where
\begin{equation}\label{eq:curvaturelattice}
 \lambda\in\Z+\frac{jr}{m}.
\end{equation}
\end{lemma}
\begin{proof}
A finite central action on a line bundle over connected $Y$ is a constant character: its eigenvalues are holomorphic functions taking values in a finite set. On $L\otimes A^{-j}$ the character is trivial. Its linearization therefore factors through $G_0$, and descent along the free $G_0$-action gives $M$. Concretely, local sections of $\pi$ identify the line bundles on overlapping open sets. The group law for the linearization is exactly the cocycle condition for these identifications.

Since $c_1(M)=bh$ in real cohomology for some $b\in\Z$, one has $\lambda=b+jr/m$. This proves \eqref{eq:curvaturelattice}. Replacing $j$ by $j+m$ changes the representative of the coset by the integer $r$, so the constraint is independent of that choice.
\end{proof}

We now compare this discrete constraint with curvature. When $r\mid m$, the coset in \eqref{eq:curvaturelattice} is contained in $(r/m)\Z$, whose smallest positive element is $r/m$. For an equivariant holomorphic map $f$ between balls, write $\omega_f$ for the form on $Y$ whose pullback to the universal cover is $f^*\kappa$. Equivariance makes this descent well-defined.

\Needspace{9\baselineskip}
\begin{proposition}[Equality for period lines]\label{prop:equality}
Let $\rho:\Lambda\to\SU(n,1)$ be a representation, and let $f:\B^n\to\B^n$ be a nonconstant holomorphic map satisfying $f(\gamma z)=\rho(\gamma)f(z)$ for $\gamma\in\Lambda$, with the given action of $\Lambda$ on the source. Let $L$ be the line bundle on $Y$ obtained by descending the pullback of the target tautological line. If $r\mid m$ and $L$ admits a $G$-linearization, then $f$ is a ball automorphism.
\end{proposition}
\begin{proof}
Use \eqref{eq:ballform} on source and target. The equivariant tautological metric descends to $L$ on $Y$, with
\[
 [\omega_f]=c_1(L)=\lambda u,\qquad
 [\kappa_Y]=\frac rm u.
\]
Schwarz--Pick gives $0\leq\omega_f\leq\kappa_Y$ on $Y$. To see the normalization directly, move a source point and its image to zero by ball automorphisms. The disk Schwarz lemma applied to $\langle f(tv),w\rangle$, for unit vectors $v,w$, gives $\|Df(0)\|\leq1$. Invariance gives the metric inequality at every point.

The derivative is nonzero on some open set. Integrating its nonnegative trace gives
\[
 0<\int_Y\omega_f\wedge\kappa_Y^{n-1}
   =\lambda\left(\frac rm\right)^{n-1}\int_Yu^n
   \leq\left(\frac rm\right)^n\int_Yu^n.
\]
Thus $0<\lambda\leq r/m$. Lemma~\ref{lem:character} forces $\lambda=r/m$.

The semipositive form $\eta=\kappa_Y-\omega_f$ now has $\int_Y\eta\wedge\kappa_Y^{n-1}=0$. Its trace with respect to $\kappa_Y$, being a continuous nonnegative function with zero integral, vanishes everywhere. Since all eigenvalues of $\eta$ are nonnegative, each must be zero. Thus, pointwise and not merely in cohomology,
\[
 \omega_f=\kappa_Y.
\]

The map $f$ is therefore a local isometry on the universal cover. Normalize $f(0)=0$. The derivative $Df(0)$ is unitary, and a further unitary change makes it the identity. For each unit vector $v$, equality in the scalar Schwarz lemma on the disk $t\mapsto tv$ gives $\langle f(tv),v\rangle=t$. Together with $\|f(tv)\|\leq|t|$, this forces $f(tv)=tv$. Every point lies on a radial disk, so the normalized map is the identity.
\end{proof}

In particular, the argument places no discreteness assumption on the target representation.

The proof of Proposition~\ref{prop:equality} also has an interpretation in terms of the Toledo invariant. With the notation of that proposition, define its normalized value by
\[
 T(\rho)
 =\Bigl(\int_Y\omega_f\wedge\kappa_Y^{n-1}\Bigr)
   \Big/\Bigl(\int_Y\kappa_Y^n\Bigr)
 =\frac{m\lambda}{r}.
\]
This normalization assigns value one to a holomorphic isometry. Lemma~\ref{lem:character} gives
\[
 T(\rho)\in\frac{m}{r}\Z+j,
\]
so $r\mid m$ makes $T(\rho)$ integral. On the other hand, positivity and the Schwarz--Pick inequality give $0<T(\rho)\leq1$. Hence $T(\rho)=1$, and the representation is maximal. Thus the divisibility hypothesis turns the descent congruence into a condition forcing maximality. For the general rigidity theory of maximal representations, see Koziarz--Maubon \cite[\S1]{KM}.

\section{Conjugate representations and arithmeticity}\label{sec:conjugates}

Retain the cover and notation of Section~\ref{sec:descent}. We now apply the descent argument to the field conjugates of the defining representation. First we put the full representation over a number field. Its finite symmetry will then allow us to apply Hodge reduction on $Y$ using the numerical-cycle hypothesis on $X$.

\Needspace{10\baselineskip}
\subsection{A field for the full representation}
\begin{lemma}\label{lem:field}
After a change of basis, $\rho_0(\Gam)\subset\SL_m(K)$ for a number field $K$ containing $\mu_m$, and every trace of $\rho_0(\Lambda)$ is an algebraic integer. For every embedding $\sigma:K\hookrightarrow\C$, the restriction $\rho_\sigma=\sigma\rho_0|_\Lambda$ is irreducible, has complex Zariski closure $\SL_m$, and satisfies
\begin{equation}\label{eq:rigidity}
 H^1\bigl(\Lambda,\mathfrak{sl}_m(\C)_{\Ad\rho_\sigma}\bigr)=0.
\end{equation}
Here $\mathfrak{sl}_m(\C)$ is the space of trace-free matrices, with $\Lambda$ acting by conjugation through $\rho_\sigma$.
\end{lemma}
\begin{proof}
The Calabi--Vesentini--Weil vanishing \cite{CV,Weil} gives $H^1(\Lambda,\mathfrak{su}(n,1))=0$. Complexification gives \eqref{eq:rigidity} for $\rho_0$. By Borel density, its complex Zariski closure is $\SL_m$, so its defining representation is irreducible. The vanishing~\eqref{eq:rigidity} is cohomological rigidity with fixed determinant: it is computed with trace-free endomorphisms, rather than all endomorphisms. Local rigidity therefore gives a number field of definition $K_0$. Since the determinant is trivial, Esnault--Groechenig \cite[Theorem 1.1]{EG} applies to this irreducible local system on the projective variety $Y$ and, after enlarging $K_0$ if necessary, supplies an invariant lattice over its ring of integers $\OO_{K_0}$. In particular, every monodromy trace is an algebraic integer. The local-monodromy condition at infinity is vacuous because $Y$ is projective.

Choose a basis realizing this restriction over $K_0$. For each $\gamma\in\Gam$, the representations $\delta\mapsto\rho_0(\delta)$ and $\delta\mapsto\rho_0(\gamma\delta\gamma^{-1})$ have matrices over $K_0$. Their intertwiner equations, imposed on finitely many generators of $\Lambda$, are linear over $K_0$. Over $\C$ the solution space is one-dimensional by irreducibility and contains $\rho_0(\gamma)$. It therefore has a nonzero $K_0$-rational solution $B_\gamma$. This matrix is invertible, and
\[
 \rho_0(\gamma)=c_\gamma B_\gamma,\qquad
 c_\gamma^m=(\det B_\gamma)^{-1}\in K_0.
\]
Adjoining these algebraic scalars for a finite generating set of $\Gam$ gives a number field $K$ for the entire representation. The central matrices $\zeta I$ show that $\mu_m\subset K$.

Extend the embedding $\sigma:K\hookrightarrow\C$ to an automorphism of $\C$. Irreducibility and complex Zariski density are preserved. A finite two-skeleton of $Y$ computes the first cohomology in \eqref{eq:rigidity} by matrices over $K$. Applying $\sigma$ preserves their ranks. Hence \eqref{eq:rigidity} holds for every conjugate.
\end{proof}

Write $\widetilde\rho_\sigma:\Gam\to\SL_m(\C)$ for the full representation obtained by applying $\sigma$ to its matrix entries, and $\rho_\sigma$ for its restriction to $\Lambda$. Throughout, the variety $Y$ remains fixed: the full representation supplies the linearization, and its restriction supplies the local system on $Y$.

\subsection{The finite symmetry of the Hodge decomposition}\label{sec:hodgesymmetry}
The vanishing~\eqref{eq:rigidity} makes $\rho_\sigma$ \emph{properly rigid}: it is isolated, modulo conjugation, among representations into its complex Zariski closure. Simpson's theorem \cite[Lemma 4.5]{Simpson} therefore makes it a polarized complex variation of Hodge structure. In terms of Higgs bundles, the $\C^*$-action scaling the Higgs field fixes a rigid point, and its fixed-point decomposition is the Hodge grading. Write the resulting stable Higgs bundle as $E_\sigma=\bigoplus E_\sigma^q$. Projectivity of $Y$ makes the holomorphic Hodge bundles algebraic, so their Chern classes define numerical cycle classes.

\begin{lemma}\label{lem:equivariance}
Every $E_\sigma^q$ has a $G$-linearization on which $\zeta I\in\mu_m$ acts by the scalar $\sigma(\zeta)$. Its numerical Chern classes lie in $\pi^*\N^*(X)_{\Q}$.
\end{lemma}
\begin{proof}
The maps
\[
 (z,v)\longmapsto(\gamma z,\widetilde\rho_\sigma(\gamma)v)
\]
descend to an action of $G$ on the flat bundle over $Y$, since $\Lambda$ is normal in $\Gam$. The central matrices act by $\sigma(\zeta)$.

Choose the harmonic metric $h_E$ for the irreducible local system with respect to the source ball metric $\kappa_Y$ \cite{Corlette}. Each element of $G$ acts by a flat bundle map covering an isometry of $\kappa_Y$, so $g^*h_E$ is harmonic for the same flat connection. Uniqueness gives $g^*h_E=c_g h_E$ with $c_g>0$, and composition gives $c_{gh}=c_gc_h$. This homomorphism from the finite group $G$ to $\R_{>0}$ is trivial. The $G$-action therefore preserves the harmonic metric, its Chern connection and its Higgs field \cite[Section 1]{Simpson}.

A stable Higgs bundle admits at most one Hodge grading up to a common translation of indices \cite[Lemma 4.1]{Simpson}. Here this uniqueness applies to the subbundles, not just their ranks. For completeness, let $R_t$ act as $t^{-q}$ on $E_\sigma^q$. Then
\[
 R_t\theta R_t^{-1}=t\theta.
\]
If $S_t$ comes from a second grading, $R_t^{-1}S_t$ commutes with $\theta$ and is a holomorphic Higgs automorphism. Stability makes it scalar. Since both grading actions are algebraic, these scalars form a character $t\mapsto t^b$ of $\C^*$. The two gradings therefore differ by a single translation of all indices.

Normalize the lowest nonzero index to be zero. Transport by an element of $G$ preserves that normalization, so the translation is zero. Thus the action preserves each Hodge piece, with the same central character.

The Chern classes are invariant under the deck group $G_0$. Algebraic pullback and pushforward give
\[
 \pi^*\pi_*\xi=\sum_{g\in G_0}g^*\xi
 \quad\text{in }\N^*(Y)_{\Q}.
\]
Thus an invariant numerical class $\xi$ is the pullback of $\pi_*\xi/\deg\pi$. Applying this to the Chern classes of the Hodge pieces proves the assertion.
\end{proof}

Under the hypotheses of Theorem~\ref{thm:numerical}, condition~\eqref{eq:numericalhyp} therefore gives
\[
 c_i(E_\sigma^q)\equiv p_{q,i}u^i,\qquad p_{q,i}\in\Q,
\]
on $Y$, where Theorem~\ref{thm:hodge} now applies. Transfer uses algebraic Chern classes throughout, so no comparison conjecture between numerical and homological equivalence is involved.

\subsection{The ball-valued period map}
We must still distinguish the flat holomorphic bundle of the local system from the holomorphic Higgs bundle determined by the Hodge metric, since the Hodge splitting is generally not holomorphic for the flat structure. At the highest piece the difference of the two $(0,1)$-operators vanishes. This agreement is what turns the line produced by Hodge reduction into a holomorphic map of balls.

\Needspace{7\baselineskip}
\begin{proposition}\label{prop:conjugates}
Suppose $\rho(X)=1$, $r\mid m$, and every nonunitary variation associated with a conjugate representation $\rho_\sigma$ has two consecutive Hodge pieces of ranks $(1,n)$ up to duality. Then, for every embedding $\sigma:K\hookrightarrow\C$, either $\rho_\sigma$ is unitary, or its projectivization is conjugate in $\operatorname{PGL}_m(\C)$ to the projectivization of $\rho_0|_\Lambda$ or of its dual.
\end{proposition}
\begin{proof}
Suppose $\rho_\sigma$ is nonunitary, and take the dual variation if necessary. Write $\widehat\rho_\sigma$ for the resulting representation and $\widehat E_\sigma$ for its Higgs bundle, whose highest piece is a line $L$ and whose lowest piece has rank $n$, with consecutive indices. The polarization is definite on each piece with opposite signs. Choosing its overall sign so that $L$ is negative gives a preserved Hermitian form of signature $(n,1)$. Choose a basis in which this form is standard. Conjugation preserves determinant one, so $\widehat\rho_\sigma$ takes values in the standard $\SU(n,1)$, whose negative-line domain is $\B^n$. We equip this target ball with the same normalized form $\kappa$ as the source.

The highest line is holomorphic also for the flat holomorphic structure. Indeed,
\[
 \nabla^{0,1}=\bar\partial_{\widehat E_\sigma}+\theta_{h_E}^\dagger,
\]
and the raising term $\theta_{h_E}^\dagger$ vanishes on $L$. A flat trivialization on the universal cover therefore gives a holomorphic equivariant map
\[
 f:\B^n\longrightarrow\B^n.
\]
It is nonconstant: a constant line would be invariant under the irreducible monodromy.

Lemma~\ref{lem:equivariance} gives a $G$-linearization on $L$, with central character $\sigma(\zeta)$, or its inverse if duality was used. This is a linearization for its flat holomorphic structure as well, since the two structures agree on $L$. Proposition~\ref{prop:equality} makes $f$ a ball automorphism. Equivariance now reads
\[
 [\widehat\rho_\sigma(\delta)]
   =f[\rho_0(\delta)]f^{-1}
   \qquad(\delta\in\Lambda).
\]
Thus the projective representations are conjugate. Undoing the possible duality gives the stated alternatives.
\end{proof}

\subsection{The adjoint trace field}\label{sec:arithmetic}

We used the coefficient field $K$ to conjugate the linear representation while retaining its central action. To establish arithmeticity, we now pass to the adjoint representation, whose traces depend only on the projective monodromy. They generate the field
\[
 k=\Q\bigl(\Tr(\Ad\rho_0(\delta)):\delta\in\Lambda\bigr)
 \subset K.
\]
We first show that $k$ is totally real using the polarizations constructed in Section~\ref{sec:hodgesymmetry}. Under the hypotheses of Proposition~\ref{prop:conjugates}, including $r\mid m$, we then show that every real factor other than the original ball factor is compact and that the adjoint monodromy preserves an integral lattice over $k$. These facts prove arithmeticity and complete the numerical theorem.

\subsubsection{Total reality.}
For any $B\in\GL_m(\C)$,
\begin{equation}\label{eq:adjointtrace}
 \Tr(\Ad B)=\Tr(B)\Tr(B^{-1})-1.
\end{equation}
Indeed, conjugation on $\End(\C^m)=\C^m\otimes(\C^m)^*$ has trace $\Tr(B)\Tr(B^{-1})$, and the scalar endomorphisms contribute one. The identity shows that adjoint traces are unchanged by scalar multiplication, conjugacy, or duality.

If $B$ preserves a nondegenerate Hermitian form with matrix $J$, then $B^{-1}=J^{-1}B^*J$. Hence
\begin{equation}\label{eq:realadjointtrace}
 \Tr(\Ad B)=|\Tr(B)|^2-1\in\R.
\end{equation}
Applying this to $\rho_0(\Lambda)<\SU(n,1)$ shows that $k\subset\R$. Write $v_0:k\hookrightarrow\R$ for this inclusion.

\begin{lemma}\label{lem:realplaces}
The adjoint trace field $k$ is totally real. Under the hypotheses of Proposition~\ref{prop:conjugates}, every embedding $\sigma:K\hookrightarrow\C$ with $\sigma|_k\ne v_0$ gives a unitary representation $\rho_\sigma$.
\end{lemma}
\begin{proof}
By Section~\ref{sec:hodgesymmetry}, each $\rho_\sigma$ underlies a polarized complex variation of Hodge structure and therefore preserves a nondegenerate Hermitian form. Equation~\eqref{eq:realadjointtrace} gives
\[
 \sigma\bigl(\Tr(\Ad\rho_0(\delta))\bigr)
   =\Tr(\Ad\rho_\sigma(\delta))
   =|\Tr(\rho_\sigma(\delta))|^2-1\in\R
\]
for every $\delta\in\Lambda$. Every embedding of $k$ into $\C$ extends to an embedding of $K$, so $k$ is totally real.

Now assume the hypotheses of Proposition~\ref{prop:conjugates}. If $\rho_\sigma$ is nonunitary, that proposition identifies it projectively with the defining representation or its dual. Since projective conjugacy and duality preserve adjoint traces, $\sigma$ fixes every generator of $k$. Thus $\sigma|_k=v_0$, proving the assertion.
\end{proof}

\subsubsection{Descent to the trace field.}
For the remainder of this subsection, assume the hypotheses of Proposition~\ref{prop:conjugates}.

Vinberg's theorem \cite[Theorem 1]{Vinberg} supplies a $k$-form $V_k$ of $\mathfrak{sl}_m(\C)$ preserved by $\Ad\rho_0(\Lambda)$. Write $\rho_{\mathrm{ad}}:\Lambda\to\GL(V_k)$ for the resulting representation and $\mathbf G$ for its Zariski closure over $k$.

The complexification of $\mathbf G$ is the adjoint group of $\SL_m$, so $\mathbf G$ is an absolutely simple adjoint $k$-group.

Choose a $k$-basis of $V_k$. Both $\rho_{\mathrm{ad}}$ and $\Ad\rho_0$ are then defined over $K$. Their complex representations are equivalent and absolutely irreducible: complex Zariski density of $\rho_0(\Lambda)$ reduces irreducibility to that of the adjoint representation of $\mathfrak{sl}_m$. Solving the finite linear intertwiner equations over $K$, as in Lemma~\ref{lem:field}, gives
\[
 \rho_{\mathrm{ad}}(\delta)=S\Ad\rho_0(\delta)S^{-1},\qquad
 S\in\GL_{m^2-1}(K).
\]
For a real embedding $\tau:k\hookrightarrow\R$, extend $\tau$ to $\sigma:K\hookrightarrow\C$. Then
\[
 \tau \rho_{\mathrm{ad}}(\delta)=\sigma(S)\Ad\rho_\sigma(\delta)\sigma(S)^{-1}.
\]
Here $\mathbf G_\tau$ denotes the real group obtained by scalar extension along $\tau$.

For every $\tau$, the subgroup $\tau \rho_{\mathrm{ad}}(\Lambda)$ is real Zariski dense in $\mathbf G_\tau$. Indeed, for a fixed degree bound, polynomials vanishing on $\rho_{\mathrm{ad}}(\Lambda)$ form the kernel of linear equations over $k$ in a finite-dimensional coefficient space. Finitely many equations suffice, so their kernel commutes with scalar extension and transport by $\tau$.

At $v_0$, conjugation by $S$ transports the real Zariski closure of $\Ad\rho_0(\Lambda)$ to $\mathbf G_{v_0}$. Although $S$ need not be real, conjugation by $S$ and by $S^{-1}$ are mutually inverse algebraic maps in the real and imaginary matrix entries. They therefore identify the real Zariski closures of the two intertwined subgroups. Borel density identifies the original closure with $\Ad\PU(n,1)$, so $\mathbf G_{v_0}(\R)\simeq\PU(n,1)$. Under this identification, $\rho_{\mathrm{ad}}(\Lambda)$ is the lattice $\bar\Lambda$.

If $\tau\ne v_0$, Lemma~\ref{lem:realplaces} makes $\rho_\sigma$ unitary. Thus the real matrices $\tau \rho_{\mathrm{ad}}(\Lambda)$ have compact closure. Averaging an inner product over that closure gives a positive definite real form which they preserve. Real Zariski density then forces all of $\mathbf G_\tau(\R)$ to preserve this form, so $\mathbf G_\tau(\R)$ is compact.

\Needspace{7\baselineskip}
\subsubsection{Integral traces and an invariant lattice.}
To complete the arithmeticity argument, we construct an integral lattice preserved by the adjoint monodromy.

\begin{mainproof}{Theorem}{thm:numerical}
We first assemble the preceding steps under the hypotheses of the theorem. Lemma~\ref{lem:equivariance} and~\eqref{eq:numericalhyp} put the Hodge-piece Chern classes in $\Q u^i$, so Theorem~\ref{thm:hodge} gives ranks $(1,n)$ up to duality for every nonunitary conjugate. Since $r\mid m$, Proposition~\ref{prop:conjugates} identifies these projective representations with the defining one or its dual. Lemma~\ref{lem:realplaces} and the descent to the trace field then show that $k$ is totally real and that $\mathbf G_\tau(\R)$ is compact for every $\tau\ne v_0$. It remains to construct an integral lattice preserved by the adjoint monodromy.

By Lemma~\ref{lem:field}, every trace of $\rho_0(\Lambda)$, including those of inverse matrices, is an algebraic integer. Identity~\eqref{eq:adjointtrace} therefore gives $\Tr(\rho_{\mathrm{ad}}(\delta))\in\OO_k$ for every $\delta\in\Lambda$, where $\OO_k$ is the ring of integers of $k$.

An $\OO_k$-lattice in $V_k$ means a finitely generated $\OO_k$-submodule spanning $V_k$ over $k$. We construct an invariant lattice explicitly. Absolute irreducibility and Burnside's theorem identify the complex span of $\rho_{\mathrm{ad}}(\Lambda)$ with all endomorphisms of $V_k\otimes_k\C$. Comparing dimensions over $k$ gives
\[
 \operatorname{span}_k \rho_{\mathrm{ad}}(\Lambda)=\End_k(V_k).
\]
Put $D=\dim_k\End_k(V_k)$ and choose a basis $e_1,\ldots,e_D$ from $\rho_{\mathrm{ad}}(\Lambda)$. The trace pairing $(x,y)\mapsto\Tr(xy)$ on $\End_k(V_k)$ is nondegenerate. Let $f_1,\ldots,f_D$ be the dual basis, so that $\Tr(e_i f_j)=\delta_{ij}$. The $\OO_k$-span
\[
 \mathcal R=\operatorname{span}_{\OO_k}\rho_{\mathrm{ad}}(\Lambda)
\]
is a ring containing the identity. For $x\in\mathcal R$, each $\Tr(xe_i)$ is in $\OO_k$, because products of elements of $\rho_{\mathrm{ad}}(\Lambda)$ remain in that group. Therefore
\[
 x=\sum_{i=1}^{D}\Tr(xe_i)f_i,
 \qquad
 \mathcal R\subset\bigoplus_{i=1}^{D}\OO_k f_i.
\]
Since $\OO_k$ is Noetherian, $\mathcal R$ is finitely generated as an $\OO_k$-module. Choose any $\OO_k$-lattice $\mathcal L_0\subset V_k$ and put $\mathcal L=\mathcal R\mathcal L_0$. This module is finitely generated and contains $\mathcal L_0$, because $1\in\mathcal R$, so it spans $V_k$. Since $\mathcal R$ is a ring containing $\rho_{\mathrm{ad}}(\Lambda)$ and its inverses, $\rho_{\mathrm{ad}}(\Lambda)\mathcal L=\mathcal L$.

Consequently $\rho_{\mathrm{ad}}(\Lambda)$ lies in the arithmetic subgroup
\[
 \Delta=\{g\in\mathbf G(k):g\mathcal L=\mathcal L\}.
\]
By Borel--Harish-Chandra \cite{BHC}, the diagonal image of $\Delta$ is a lattice in the product of the archimedean groups. Projection through the compact factors is proper and preserves finite covolume, so $\Delta_{v_0}$ is a lattice in $\PU(n,1)$. Since both $\Delta_{v_0}$ and its subgroup $\rho_{\mathrm{ad}}(\Lambda)$ have finite covolume, $[\Delta_{v_0}:\rho_{\mathrm{ad}}(\Lambda)]<\infty$. The group $\rho_{\mathrm{ad}}(\Lambda)$ identifies with the finite-index subgroup $\bar\Lambda$ of $\Gamma$, proving arithmeticity.
\end{mainproof}

For the general trace-field and integrality framework for complex hyperbolic lattices, see also \cite[Theorem 1.5 and Section 7]{BFMS}.

\Needspace{4\baselineskip}
\begin{mainproof}{Theorem}{thm:main}
If $X$ has the Betti numbers of $\PP^n$, then $e(X)=n+1$. The sign in~\eqref{eq:proportionality} makes $n$ even, and the same identity gives $\chi(\OO_X)=1$ and $K_X^n=(n+1)^n$. Ample powers span every even rational cohomology group. Since homologically trivial algebraic classes are numerically trivial,~\eqref{eq:numericalhyp} follows. In particular $\rho(X)=1$. The identity
\[
 r^nH^n=(n+1)^n
\]
and integrality of $H^n$ give $r\mid n+1$ by comparison of prime exponents. The numerical theorem applies.

Now assume only that $n$ is even and $b_n(X)=1$. Hard Lefschetz and Poincar\'e duality force $b_{2i}(X)=1$ for every $i$. Thus, by~\eqref{eq:proportionality},
\[
 0<(n+1)\chi(\OO_X)
  =n+1-\sum_{i=0}^{n-1}b_{2i+1}(X)\leq n+1.
\]
Integrality forces $\chi(\OO_X)=1$ and all odd Betti numbers to vanish. This reduces to the preceding case.
\end{mainproof}

\section{Geometric consequences}\label{sec:applications}

We combine arithmeticity with Prasad--Yeung's results in \cite{PY} to obtain dimension restrictions and the geometric characterizations stated in the introduction.

\subsection{Dimension restrictions}\label{sec:nonexistence}
For ball quotients with the Betti numbers of $\PP^n$, Theorem~\ref{thm:main} allows us to apply Prasad--Yeung's dimension restriction directly.

\begin{mainproof}{Corollary}{cor:dimensions}
By Theorem~\ref{thm:main}, $X$ is arithmetic. Together with the prescribed Betti numbers, this makes $X$ an arithmetic fake projective space in the sense of Prasad--Yeung. Proportionality excludes odd dimension, and their dimension restriction \cite[Theorems~2 and~3]{PY} then gives $n=2$ or $4$.
\end{mainproof}

\Needspace{9\baselineskip}
For Corollary~\ref{cor:numericalnonexistence}, the numerical hypotheses do not prescribe all the Betti numbers. We therefore use the following consequence of Prasad--Yeung's volume results \cite[Theorems~1 and~2]{PY}.

\begin{proposition}[Prasad--Yeung]\label{prop:PYvolume}
There is no smooth compact arithmetic ball quotient $X$ of complex dimension $n\geq6$ with $\chi(\OO_X)=1$.
\end{proposition}
\begin{proof}
Suppose that such a quotient $X=\B^n/\Gamma$ exists. The proportionality identities~\eqref{eq:proportionality} give
\[
 e(X)=(n+1)\chi(\OO_X)=n+1,\qquad
 (-1)^n\chi(\OO_X)>0.
\]
Thus $n$ is even, and $m=n+1\geq7$ is odd.

Let $\Gam$ be the full inverse image of $\Gamma$ under $\SU(n,1)\to\PU(n,1)$. It is a cocompact arithmetic lattice, and the kernel of $\Gam\to\Gamma$ has order $m$. Choose a torsion-free subgroup $\Gamma'<\Gam$ of finite index $M$. Since $\Gamma'$ meets the central kernel trivially, its image in $\Gamma$ has index $M/m$. Hence $\B^n/\Gamma'\to X$ is a finite covering of degree $M/m$.

Write $\chi_{\mathrm{orb}}$ for Wall's group-theoretic orbifold Euler characteristic. Its definition, the contractibility of the ball, and multiplicativity of Euler characteristic under finite coverings give
\[
 \chi_{\mathrm{orb}}(\Gam)
 =\frac{\chi(\Gamma')}{M}
 =\frac{e(\B^n/\Gamma')}{M}
 =\frac{e(X)}{m}
 =1.
\]
The compact dual of $\B^n$ is $\PP^n$, whose Euler characteristic is $m$. Thus the normalized Haar measure used by Prasad--Yeung satisfies \cite[p.~381]{PY}
\[
 \mu\!\left(\SU(n,1)/\Gam\right)
 =\frac{\chi_{\mathrm{orb}}(\Gam)}{m}
 =\frac{1}{m}.
\]

As in \cite[pp.~380--381]{PY}, take a maximal arithmetic lattice $\Delta$ containing $\Gam$, and put $d=[\Delta:\Gam]$. The lattice $\Delta$ is cocompact because it contains $\Gam$ with finite index, and
\[
 \mu\bigl(\SU(n,1)/\Delta\bigr)
 =\frac{\mu\bigl(\SU(n,1)/\Gam\bigr)}{d}
 =\frac{1}{md}.
\]

Prasad--Yeung's parameter $n$ is our $m$, and their group has a single noncompact real factor. Their volume exclusion \cite[Theorems~1 and~2]{PY} rules out cocompact maximal arithmetic lattices of covolume at most $1/m$ for odd $m>7$, and of covolume a submultiple of $1/7$ for $m=7$. The covolume $1/(md)$ satisfies the relevant condition in both cases, giving a contradiction.
\end{proof}

\Needspace{10\baselineskip}
Combining this obstruction with Theorem~\ref{thm:numerical} gives the numerical dimension restriction.

\begin{corollary}\label{cor:numericalnonexistence}
There is no smooth compact ball quotient $X$ of even dimension $n\geq6$ satisfying
\[
 \chi(\OO_X)=1,\qquad
 \dim_{\Q}\N^i(X)_{\Q}=1\quad(0\leq i\leq n).
\]
\end{corollary}
\begin{proof}
The condition $\chi(\OO_X)=1$ gives $r^nH^n=(n+1)^n$ by~\eqref{eq:proportionality}. Since $H^n$ is an integer, $r\mid n+1$. Theorem~\ref{thm:numerical} makes $X$ arithmetic, contradicting Proposition~\ref{prop:PYvolume}.
\end{proof}

Corollary~\ref{cor:numericalnonexistence} forces an additional numerical cycle class. Indeed, let $X$ be a smooth compact ball quotient of even dimension $n\geq6$ with $\chi(\OO_X)=1$, and fix an ample divisor class $h$. Each power $h^i$ is numerically nonzero, since $h^i\cdot h^{n-i}=h^n>0$. Thus every $\N^i(X)_{\Q}$ has dimension at least one. The corollary implies that at least one has dimension greater than one, so there is an algebraic cycle whose numerical class is not a rational multiple of $h^i$.

We can choose its codimension to satisfy $1\leq i\leq n/2$, since $\N^0(X)_{\Q}$ and $\N^n(X)_{\Q}$ are one-dimensional and numerical equivalence makes the pairing between $\N^i(X)_{\Q}$ and $\N^{n-i}(X)_{\Q}$ nondegenerate. These spaces therefore have the same dimension, so an additional class above the middle codimension also forces one in the complementary codimension below it.

\Needspace{17\baselineskip}
\subsection{Fourfolds with the rational Betti numbers of \texorpdfstring{$\PP^4$}{P4}}
\label{sec:fourfolds}
We now consider compact K\"ahler fourfolds with the rational Betti numbers of $\PP^4$, without any assumption on their universal cover. The geometric trichotomy below is already contained in Yeung's Theorem~1.2 \cite{YeungFour}. Its Fano case is due to Wilson \cite[p.~16]{Wilson}. Our contribution is the arithmeticity of the ball-quotient alternative, which allows us to apply the classification of Prasad--Yeung.

Following Galkin--\allowbreak Katzarkov--\allowbreak Mellit--\allowbreak Shinder \cite[p.~7]{GKMS}, we call a smooth complex projective fourfold with the rational Betti numbers of $\PP^4$ a \emph{Wilson fourfold} if its Chern numbers satisfy
\[
 (c_1^4,c_1^2c_2,c_2^2,c_1c_3,c_4)=(225,150,100,50,5),
\]
where $c_i=c_i(T_X)$.

\begin{corollary}\label{cor:fourfoldtrichotomy}
Let $X$ be a compact K\"ahler fourfold with the rational Betti numbers of $\PP^4$. Exactly one of the following holds:
\begin{enumerate}
\item $X$ is biholomorphic to $\PP^4$.
\item $X=\B^4/\Gamma$, where $\Gamma$ is arithmetic and belongs to one of the commensurability classes described by Prasad--Yeung.
\item $X$ is a Wilson fourfold.
\end{enumerate}
\end{corollary}
\begin{proof}
The Hodge numbers of $X$ coincide with those of $\PP^4$. In particular, \mbox{$h^{2,0}(X)=0$}, so $X$ is projective by Kodaira's embedding theorem. The theorem of Hirzebruch--Riemann--Roch then gives $c_1c_3=50$, so $c_1(X)\ne0$ in $H^2(X,\Q)$. As $H^2(X,\Q)$ is one-dimensional and contains an ample class, either $-K_X$ or $K_X$ is ample. If $-K_X$ is ample, Wilson's theorem \cite[p.~16]{Wilson} shows that $X$ is either $\PP^4$ or a Wilson fourfold of Fano index one. If $K_X$ is ample, the Miyaoka--Yau inequality is available, and Yeung's theorem \cite[Theorem~1.2]{YeungFour} shows that $X$ is either a Wilson fourfold or a compact ball quotient. In the latter case, Theorem~\ref{thm:main} makes the uniformizing lattice arithmetic, and Prasad--Yeung \cite{PY} place it in one of the commensurability classes of (2).

The alternatives are mutually exclusive. The canonical bundle is anti-ample on $\PP^4$ and ample on a ball quotient, and both have $c_1^4=625$ (by~\eqref{eq:proportionality} in the ball case), whereas a Wilson fourfold has \mbox{$c_1^4=225$}.
\end{proof}

Whether Wilson fourfolds exist remains open, both in the Fano and general type cases. Their Chern numbers exclude ball uniformization, so our arithmeticity theorem does not settle this existence problem.

Galkin--\allowbreak Katzarkov--\allowbreak Mellit--\allowbreak Shinder prove that Wilson fourfolds admit no full exceptional collection \cite[\S2]{GKMS}. This obstruction enters the categorical characterization below.

Alternative (2) specifies commensurability classes. Enumerating the torsion-free lattices in those classes whose quotients have the required Betti numbers remains a separate problem.

\subsection{Integral homology and Debarre's question}\label{sec:homology}\label{sec:Debarre}
\begin{corollary}\label{cor:homology}
If $X$ is a smooth compact ball quotient with the rational Betti numbers of $\PP^4$, then $H_1(X,\Z)$ is a nonzero finite group.
\end{corollary}
\begin{proof}
Write $X=\B^4/\Gamma$. Theorem~\ref{thm:main} makes $\Gamma$ arithmetic. Prasad--Yeung's Theorem~4~\cite{PY} then gives $H_1(X,\Z)\ne0$, and this group is finite because $b_1(X)=0$.
\end{proof}

\Needspace{4\baselineskip}
\begin{mainproof}{Corollary}{cor:Debarre}
By Debarre's theorem \cite[Theorem 2]{Debarre}, either $X$ is biholomorphic to $\PP^n$, or $X$ is a smooth compact ball quotient of dimension four or six. Corollary~\ref{cor:dimensions} excludes dimension six. In dimension four, Corollary~\ref{cor:homology} gives $H_1(X,\Z)\ne0$.

However, the integral cohomology hypothesis gives $H^1(X,\Z)=0$ and torsion-free $H^2(X,\Z)$. By the universal coefficient theorem, the first condition makes $H_1(X,\Z)$ finite, while the second forces $\operatorname{Ext}^1_\Z(H_1(X,\Z),\Z)=0$. A finite abelian group has vanishing Ext group against $\Z$ only when it is zero, contradicting Corollary~\ref{cor:homology}.
\end{mainproof}

\subsection{Fake projective spaces and ball uniformization}\label{sec:fake}
For a variety whose universal cover is not prescribed, the canonical Hilbert polynomial provides a geometric route to ball uniformization. In dimension two, the term \emph{fake projective space} refers to a fake projective plane as defined in the introduction. In dimensions $n\geq3$, we follow Galkin--\allowbreak Katzarkov--\allowbreak Mellit--\allowbreak Shinder \cite{GKMSplanes} and use this term for a smooth complex projective variety $X$ of dimension $n$ that is of general type, has the rational Betti numbers of $\PP^n$, and satisfies
\[
 \chi(X,K_X^{\otimes\ell})
 =\chi(\PP^n,K_{\PP^n}^{\otimes\ell})\qquad(\ell\in\Z).
\]
Here $\ell\mapsto\chi(X,K_X^{\otimes\ell})$ is the \emph{canonical Hilbert polynomial} of $X$, so the last condition requires it to agree with that of $\PP^n$.

\Needspace{7\baselineskip}
In dimension two, the conditions above are equivalent to the definition of a fake projective plane given in the introduction. A fake projective plane in the sense of the introduction is projective of general type, with $K_X^2=9$ and $\chi(\OO_X)=1$, so the theorem of Hirzebruch--Riemann--Roch gives
\[
 \chi(X,K_X^{\otimes\ell})=1+\frac92\ell(\ell-1)
\]
exactly as for $\PP^2$. Conversely, a smooth projective surface satisfying the conditions above has the Betti numbers of $\PP^2$ and cannot be biholomorphic to $\PP^2$, since it is of general type.

In higher dimensions, the canonical Hilbert polynomial condition imposes a further restriction: in dimension four its leading coefficient forces $K_X^4=625$, excluding alternative (3) of Corollary~\ref{cor:fourfoldtrichotomy}.

\begin{corollary}[Fake projective spaces]\label{cor:fake}
A fake projective space can exist only in dimension two or four.
\end{corollary}
\begin{proof}
The Betti numbers give $\rho(X)=1$. Since $K_X$ is big, it is numerically a positive multiple of an ample class and is therefore ample. The leading coefficient of the canonical Hilbert polynomial gives $K_X^n=(-1)^n(n+1)^n$. Since $K_X$ is ample, $n$ is even and $K_X^n=(n+1)^n$. The theorem of Hirzebruch--Riemann--Roch expresses the coefficient of $\ell^{n-2}$ as
\[
 \frac{K_X^n+c_2(T_X)\cdot K_X^{n-2}}{12(n-2)!}.
\]
Comparison with $\PP^n$ therefore gives
\[
 c_2(T_X)\cdot K_X^{n-2}=\frac{n(n+1)^{n-1}}2.
\]
Thus
\[
 2(n+1)c_2(T_X)\cdot K_X^{n-2}=nK_X^n.
\]
The equality case of the Miyaoka--Yau inequality for an ample canonical bundle \cite[Theorem 4 and Remark (iii)]{Yau} makes $X$ a compact ball quotient and Corollary~\ref{cor:dimensions} gives the conclusion.
\end{proof}

For varieties with ample canonical bundle, the Betti-number hypothesis alone forces strictness in the Miyaoka--Yau inequality in dimensions at least six.

\begin{corollary}[Strict Miyaoka--Yau inequality]\label{cor:strictMY}
Let $X$ be a smooth projective $n$-fold with $n\geq6$, ample canonical bundle, and the rational Betti numbers of $\PP^n$. Then
\[
 \bigl(2(n+1)c_2(T_X)-nc_1(T_X)^2\bigr)\cdot K_X^{n-2}>0.
\]
\end{corollary}
\begin{proof}
The Miyaoka--Yau inequality makes the left-hand side nonnegative. Equality would make $X$ a compact ball quotient \cite[Theorem~4 and Remark~(iii)]{Yau}, contrary to Corollary~\ref{cor:dimensions}.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Full exceptional collections}\label{sec:category}
Let $X$ be a smooth complex projective variety of dimension $n$. Recall that $E\in\Db(X)$ is \emph{exceptional} if $\Hom(E,E)=\C$ and $\Hom(E,E[k])=0$ for $k\ne0$. An \emph{exceptional collection} is an ordered collection of exceptional objects $(E_1,\ldots,E_s)$ such that $\Hom(E_j,E_i[k])=0$ for $j>i$ and all $k$. It is \emph{full} if it generates $\Db(X)$ as a triangulated category closed under direct summands. No strongness assumption is imposed.

Galkin--\allowbreak Katzarkov--\allowbreak Mellit--\allowbreak Shinder \cite[Proposition 2.1]{GKMS} show that if $X$ admits a full exceptional collection of length $s$, then
\[
 H_1(X,\Z)=0,\qquad h^{p,q}(X)=0\quad(p\ne q),\qquad
 \sum_{p=0}^{n}h^{p,p}(X)=s.
\]
If $s=n+1$, the nonzero ample powers account for all these diagonal classes, so $X$ has the Betti numbers of $\PP^n$. Fullness is essential. An exceptional collection of the expected length alone does not imply vanishing of first homology. For example, Keum's fake projective planes with automorphism group of order $21$ admit exceptional collections of length three that are not full \cite{GKMSplanes}.

\Needspace{4\baselineskip}
\begin{mainproof}{Corollary}{cor:minifold}
The reduction in \cite{GKMS} shows that a four-dimensional minifold other than $\PP^4$ would be a nonarithmetic fake projective space in the sense of Section~\ref{sec:fake}. The uniformization argument in the proof of Corollary~\ref{cor:fake} makes it a compact ball quotient. Its uniformizing lattice is arithmetic by Theorem~\ref{thm:main}, a contradiction. Conversely, Beilinson's theorem \cite{Beilinson} gives the full exceptional collection
\[
 \bigl(\OO_{\PP^4},\OO_{\PP^4}(1),\OO_{\PP^4}(2),
              \OO_{\PP^4}(3),\OO_{\PP^4}(4)\bigr).\qedhere
\]
\end{mainproof}

\Needspace{4\baselineskip}
\begin{mainproof}{Corollary}{cor:ballcollections}
A compact ball quotient of dimension one is a curve of genus at least two, whose off-diagonal Hodge numbers exclude a full exceptional collection. Now let $X$ be a compact ball quotient of dimension $n\geq2$ admitting a full exceptional collection. The preceding Hodge identities give $\chi(\OO_X)=1$ and vanishing of all odd Betti numbers. Proportionality~\eqref{eq:proportionality} forces $n$ to be even and gives
\[
 \sum_{i=0}^{n}b_{2i}(X)=e(X)=n+1.
\]
Each $b_{2i}(X)$ is at least one because ample powers are nonzero, so $X$ has the Betti numbers of $\PP^n$. The length of the collection is therefore $n+1$, and $X$ is a minifold. Corollary~\ref{cor:dimensions} leaves only $n=2$ or $4$. The surface classification \cite[Theorem~1.1(1)]{GKMS} and Corollary~\ref{cor:minifold} then give $X\cong\PP^n$, contrary to the ampleness of $K_X$.
\end{mainproof}

Galkin et al.\ expect every minifold to be Fano \cite[Introduction]{GKMS}. Their classification in dimensions at most three, together with the fourfold result, establishes this in every positive dimension at most four.

\Needspace{10\baselineskip}
\subsubsection*{Acknowledgements.}
I thank Elizabeth Gasparim for reading a preliminary version of this paper and for her valuable feedback. I am grateful to my PhD advisor, Ludmil Katzarkov, for introducing me to fake projective spaces when we first met in Vienna in 2015, an encounter from which this work ultimately grew.

I also thank Carlos Simpson, whose course on nonabelian Hodge theory at the University of Miami was a formative influence during my early graduate studies. I am grateful to the University of Miami for the stimulating environment it provided during those years.

I used OpenAI's ChatGPT as an aid in exploring mathematical arguments and preparing the manuscript. I take full responsibility for the mathematical content and the final text.

\bigskip
\noindent\textsc{Nuno Filipe Cardoso}\\[2pt]
\textit{Email address:} \href{mailto:nuno.caardoso@gmail.com}{\texttt{nuno.caardoso@gmail.com}}

\end{document}